\documentclass[11pt,a4paper,twoside]{article}
\usepackage{iftex}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\ifPDFTeX
\usepackage[T1]{fontenc}\usepackage{lmodern}
\else
\usepackage{fontspec}
\fi
\usepackage[textwidth=153mm,textheight=235mm,headheight=14pt,headsep=7mm,centering]{geometry}
\usepackage{booktabs,enumitem,fancyhdr,titlesec,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf,labelsep=space]{caption}
\ifPDFTeX\usepackage[protrusion=true,expansion=true]{microtype}\fi
\usepackage{hyperref}
\def\authorline{Gaozhe Jiang}
\newcommand{\institute}{Institute of Operations Research and Analytics}
\newcommand{\university}{National University of Singapore, Singapore}
\newcommand{\contactemail}{e0945601@u.nus.edu}
\hypersetup{hidelinks,bookmarksnumbered=true,pdfauthor={\authorline},
pdftitle={Local expansions of ground-state energies for long-range lattice gases}}
\titleformat{\section}{\large\bfseries}{\thesection.}{.52em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection.}{.52em}{}
\titlespacing*{\section}{0pt}{3ex plus .8ex minus .5ex}{1.3ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .6ex minus .5ex}{.9ex}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.25em,itemsep=3pt,parsep=0pt}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\E}{\mathbb E}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cX}{\mathcal X}
\newcommand{\op}{\mathrm{op}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\pp}{\mathsf P}
\newcommand{\qq}{\mathsf Q}
\newcommand{\eqbit}[2]{\one_{\{#1=#2\}}}
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\doilink}[1]{\url{https://doi.org/#1}}
\newcommand{\preprint}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\im}{im}

\begin{document}
\thispagestyle{empty}
\fancyfoot[C]{}
\fancypagestyle{draftfirst}{\fancyhf{}\fancyfoot[C]{}}
\thispagestyle{draftfirst}
\enlargethispage{6pt}
\vspace*{-42pt}
\begingroup\centering
{\LARGE\bfseries Local expansions of ground-state energies\\[4pt]
for long-range lattice gases\par}
\vspace{8pt}{\large\authorline\par}
\vspace{3pt}
{\small \institute\par
\university\par
\textit{Corresponding author} \href{mailto:\contactemail}{\texttt{\contactemail}}\quad
ORCID \href{https://orcid.org/0009-0006-8015-9223}{0009-0006-8015-9223}\par}
\endgroup
\vspace{3pt}
\begin{list}{}{\setlength{\leftmargin}{4mm}\setlength{\rightmargin}{4mm}}
\item[]\small
\textbf{Abstract.} At zero temperature, minimizing an energy on a few sites can give a poor
estimate of the ground-state energy per site of a large system. We study
when sums of functions of at most $k$ labelled sites approximate this
quantity uniformly in the volume. We allow arbitrary external fields and
signed pair interactions in a classical binary lattice gas, with absolute
row sums bounded by one. When bonds may be placed arbitrarily subject to
a concave bound on each ordered row, we prove that uniform approximation
is equivalent to uniform integrability of the allowed row profiles.
A different conclusion holds on periodic lattices of fixed dimension.
For every prescribed nonincreasing radial majorant with the same row
bound, sampling nested spatial partitions yields a convergent series
with nonnegative corrections. The contrast is sharp at the normalized
power law $r^{-D}$ in dimension $D$. At every fixed order $k\ge 2$,
the worst error of uniform subset sampling with rescaled bonds is
$1/2$, whereas the error of the geometric expansion tends uniformly
to zero. The expansion uses known positions and volume-dependent
weights and requires no translation symmetry of the actual couplings.
finite-volume approximation, multiscale sampling.
\end{list}

\section{Introduction}\label{s:intro}
At zero temperature the state that minimizes the energy on a small
set of sites may have little in common with the restriction of a global
minimizer. The effect is particularly pronounced for long-range interactions.
For instance, at the marginal power $r^{-D}$ in a periodic box of side $N$,
distances below $\sqrt N$ account for asymptotically half the interaction
at a site. A uniformly chosen set of any fixed number of sites is unlikely
to contain even one pair that close. Does this discrepancy rule out
an expansion in small subsystems, or can knowledge of their locations
compensate for the missing interactions?

We address this question at finite volume. The quantity to be controlled
is the absolute error in the ground-state energy per site, uniformly in
the number of sites. We allow a different local function on each labelled
subset. Such a function may use the geometry and any specified bounds on
the interactions, but the variable data on which it depends must lie in
the subset. This distinction separates two questions. One asks how well
a particular expansion performs. The other asks whether \emph{any} sum
of functions of a given order can be accurate.

The distinction already matters for dense homogeneous interactions.
Let $x_i\in\{0,1\}$, $m=\sum_i x_i$, and put
\[
 H(x)=\frac m4-\frac1n\binom m2 .
\]
Every subsystem of at most $n/2$ sites with the original coefficients
has minimum zero. All its inclusion--exclusion weights vanish. Yet
the minimum per site in the full system tends to $-1/4$, by concavity
in $m$. Reweighting the pairs in a restricted system changes the answer
to the approximation question. We shall give both a criterion for the
success of such a construction and examples that defeat all local sums.

\newpage
\noindent The marginal power law makes the role of geometry particularly clear.
A bound on the ordered strengths in each row allows a family of systems
on which every fixed-order approximation has a positive worst-case error.
Enforcing the corresponding distance bound on a lattice restores uniform
convergence. The distinction lies in which sites can be close neighbours
of one another.

\subsection{Relation to previous work}
In numerical linked-cluster expansions the weight of a cluster is obtained
by subtracting the weights of its proper subclusters from the value of
an observable on that cluster \cite{rigol}. Such a prescription imposes
consistency across volumes. Our functions may depend on the ambient
volume and on a prescribed majorant. The lower bounds apply in particular
to ordinary induced-subsystem weights. The upper bounds use the extra
freedom to reweight interactions. The expansions need not vanish on
subsets disconnected in the graph of nonzero bonds.

For long-range spin systems, the relation between spatial coarse graining
and thermodynamic mean-field theory has been studied, for example, by
Mori \cite{mori}. Here only a majorant has spatial symmetry. The actual
bonds can vary in sign and magnitude from pair to pair. No thermodynamic
limit for a fixed sequence of samples is assumed. In the theory of weighted
graph limits, convergence of ground-state energies is related to cut
metrics and quotient convergence \cite{borgs,bccz}. Our notion of order
counts sites inspected in one summand of a finite-volume formula.

Alon, Fernandez de la Vega, Kannan and Karpinski \cite{afkk} used
uniform sampling to approximate dense constraint problems. Jain, Koehler
and Mossel \cite{jkm} proved polynomial vertex sample bounds for the
free energy of Ising models by rescaling the interactions on an induced
subsystem. At the marginal power considered here, a fixed uniform sample
typically misses nearly all the interaction mass. To obtain a bound
independent of volume, we first sample distance scales and then sample
sites conditionally within nested blocks.

Our comparison of quadratic minima uses the minimax and symmetrization
argument of I.~Bender and R.~Krauthgamer (\emph{Optimal sample complexity
for Max-Cut}, \preprint{2611.03205}, 2026). We give versions for
inhomogeneous fields, sampling without replacement and simultaneous
sampling in separate blocks. The latter uses a vector contraction
inequality of the type proved by Maurer \cite{maurer}. Structural
approximation by bounded-complexity instances is also studied through
pliability \cite{rwz}.

Our lower bound uses the familiar relation between a binary code and
independence of its coordinate projections. The code is constructed
by a sparse parity-check argument in the spirit of Gallager \cite{gallager}.
Local parity consistency also occurs in lower bounds for semidefinite
relaxations \cite{schoen}. Here we compare two probability measures on
actual Hamiltonians. Their low-order input distributions coincide.
The reduction to regular, everywhere positive pair interactions preserves
this equality, including in a model in which every coupling is given
in advance.

\subsection{Outline}
Section~\ref{s:results} states the results. Section~\ref{s:uniform} gives the
uniform-sampling estimates. Section~\ref{s:code} proves the converse
for arbitrary placements. The geometric argument in Sections~\ref{s:scale}
and \ref{s:radial} first reduces the number of distance scales and then
the number of sites per scale. Section~\ref{s:pos} converts bounded
observations into one series with fixed coefficients. The appendices
give dual formulations and exact finite examples.

\section{Setting and main results}\label{s:results}
\subsection{The observation model}
Write $V=\{1,\ldots,n\}$, $n\ge2$. The state at $i$ is an occupation
number $x_i\in\{0,1\}$. Denote the input by $X=(c,J)$, where $c\in\R^n$
and $J$ is a real symmetric matrix with zero diagonal. We use the energy unit
in which $\max_i\sum_{j\ne i}|J_{ij}|\le1$. Set
\begin{equation}\label{e:cost}
 H_X(x)=\sum_i c_ix_i+\sum_{i<j}J_{ij}x_ix_j,\quad
 E(X)=\min_x H_X(x),\quad
 f(X)=\frac{E(X)-\sum_i\min(0,c_i)}{n}.
\end{equation}
The change of variables $x_i=(1+\sigma_i)/2$ gives an Ising Hamiltonian
with shifted fields. We work in occupation variables throughout, so that
a restriction to a set of sites has an unambiguous meaning.

The subtracted term can be restored exactly from one-site data. For the
residual $f$ one may replace every field by its truncation to $[-1,1]$.
Indeed, at either endpoint the preferred value of the bit minimizes the
cost whatever the other bits do. Moving the field farther out leaves
the shifted minimum unchanged. This argument applies successively at all
sites. We henceforth use the shifted local cost
$h_i(x_i)=c_ix_i-\min(0,c_i)$ with the clipped field, so $0\le h_i\le1$.
Using the minimizing bits for the site terms as one trial state gives
\begin{equation}\label{e:range}
 -\frac1n\sum_{i<j}(-J_{ij})_+\le f(X)
 \le\frac1n\sum_{i<j}(J_{ij})_+,\qquad |f(X)|\le\tfrac12 .
\end{equation}

For $S\subseteq V$, let $X_S=(c|_S,J|_{S\times S})$. A local sum of
order at most $k$ is an expression
\begin{equation}\label{e:sum}
 L_k(X)=\sum_{\substack{S\subseteq V\\|S|\le k}}g_S(X_S).
\end{equation}
The sets carry their original labels. Locality here refers to the number
of sites in one term, irrespective of spatial diameter. A constant is
allowed. Data fixed in advance for a whole class, such as $n$, the site
positions, a common majorant or a fixed matrix, can enter every $g_S$.
The functions can be different at different cutoffs unless we specify
a single series. We impose no bound on their number, size or evaluation
cost. Continuous functions suffice for our upper bounds, while the
finite-support obstructions hold for arbitrary real-valued functions.
An arbitrary nonlinear operation on the entire list of pair observations
is excluded by \eqref{e:sum}, since that list already determines $X$.

\subsection{Uniform subsets and arbitrary placements}
For $|S|=q\ge2$ define
\begin{equation}\label{e:Ak}
 a_X(S)=\frac1q\min_{x_S}
 \left\{\sum_{i\in S} h_i(x_i)+\frac{n-1}{q-1}
          \sum_{\{i,j\}\subseteq S}J_{ij}x_ix_j\right\},
 \qquad A_k(X)=\binom nk^{-1}\sum_{|S|=k}a_X(S).
\end{equation}
Use $A_k=f$ for $k\ge n$. The factor $(n-1)/(q-1)$ makes the restricted
energy density of any fixed configuration unbiased. The minimum is
generally biased downwards.

Let $F_n:\{0,\ldots,n-1\}\to[0,1]$ be nondecreasing with nonincreasing
first differences and $F_n(0)=0$. Sort the absolute off-diagonal entries
of row $i$ as $b_{i,(1)}\ge\cdots\ge b_{i,(n-1)}$. We admit all placements
and all fields in the class
\[
 \cA(F_n)=\left\{ X:\ \sum_{\ell=1}^r b_{i,(\ell)}\le F_n(r)
      \quad(i\in V,\ 1\le r<n)\right\}.
\]
The best uniform error on this class is
\[
 e_{n,k}=\inf_{L_k}\sup_{X\in\cA(F_n)}|f(X)-L_k(X)|.
\]

\par\ifdim\dimexpr\pagegoal-\pagetotal\relax<16\baselineskip\newpage\fi
\begin{thm}[Criterion for arbitrary placements]\label{t:profile}
The following three conditions are equivalent.
\begin{align}
 &\lim_{k\to\infty}\sup_n e_{n,k}=0, \label{e:best}\\
 &\lim_{k\to\infty}\sup_n\sup_{X\in\cA(F_n)}(f(X)-A_k(X))=0, \label{e:typical}\\
 &\lim_{\delta\downarrow0}\sup_{n\ge2}
       F_n(\lfloor\delta(n-1)\rfloor)=0.                       \label{e:iff}
\end{align}
The bounds used below are quantitative. Put $A=2^{14}$, $L=92A$ and
$u=\min(k,\lfloor n/2\rfloor)$.
For $2\le k<n$ one has
\begin{align}
 0\le f(X)-A_k(X)
 &\le\min\left\{\frac12,\ \min_{1\le r<n}
  \left[F_n(r)+3\sqrt{\frac{2n}{ru}}+\frac1{2u}\right]\right\},
                    && X\in\cA(F_n),\label{e:upper}\\
 e_{n,k}&\ge 2^{-18}F_n(\lfloor n/(Lk)\rfloor),&& n\ge Lk.
 \label{e:lower}
\end{align}
The lower bound holds on a subfamily with one fixed, known interaction
matrix. A second subfamily has constant fields and gives the same lower
bound even if a term may inspect all bonds incident to its sites.
\end{thm}

The integrability formulation of \eqref{e:iff} is literal. On $(0,1]$
take the step function with value
$(n-1)(F_n(j)-F_n(j-1))$ on the $j$th of $n-1$ equal subintervals.
It is decreasing and has integral at most one. The integral over an
initial segment of length $\delta$ is the linear interpolation of $F_n$
at $\delta(n-1)$. For $n-1\ge1/\delta$ this is bounded by
$F_n(\lfloor2\delta(n-1)\rfloor)$. For the other sizes one may first
discard a fixed finite set of $n$ and then bound this integral by
$F_n(1)$, which tends to zero under \eqref{e:iff}. For decreasing
functions the largest integral over a set of given measure occurs on
the initial segment. This proves equivalence with uniform integrability.

\subsection{Known geometry}
On the torus $V_N=(\mathbb Z/N\mathbb Z)^D$ let $n=N^D$, $N\ge2$,
and let $r_{ij}$ be periodic $\ell^\infty$ distance. A prescribed
function $g_N$ on the positive distances defines the class
\begin{equation}\label{e:radclass}
 |J_{ij}|\le g_N(r_{ij}),\qquad
 g_N\ge0\ \text{nonincreasing},\qquad
 \sum_{j\ne i}g_N(r_{ij})\le1 .
\end{equation}
The majorant is part of the data given in advance. All constants in
the next theorem are independent of its choice.
Write
\[
 \rho_D(k)=\left(\frac{(\log\log k)^2}{\sqrt{\log k}}\right)^{1/(D+1)}
 \qquad (k\ge 16).
\]

\begin{thm}[Radial majorants]\label{t:radial}
In every fixed dimension $D$, the classes \eqref{e:radclass} admit a
series of continuous nonnegative corrections, fixed independently of
the cutoff, such that
\begin{equation}\label{e:series}
 B_k=-1+\sum_{|S|\le k} w_S(X_S),\quad
 B_k\le B_{k+1}\le B_n=f,\quad
 \sup_{N,g_N,X}(f-B_k)\le C_D\rho_D(k)
\end{equation}
for all sufficiently large $k$. Here $w_S\ge0$ and the dependence of
the functions on $N$ and $g_N$ is suppressed.
\end{thm}

For comparison, take the normalized power law
\begin{equation}\label{e:power}
 g_N(r)=\frac{r^{-s}}{\sum_{j\ne i}r_{ij}^{-s}},\qquad s\ge0,
\end{equation}
and let $\mathcal U_{D,s}(k)$ be the supremum of $f-A_k$ over all sizes,
fields and interactions in the corresponding classes.

\begin{thm}[Uniform subset sampling]\label{t:power}
For $0\le s<D$ the error satisfies
\begin{equation}\label{e:sharp}
 \mathcal U_{D,s}(k)\asymp_{D,s}
 \begin{cases}
 k^{-1/2},& 0\le s<D/2,\\
 (\log k/k)^{1/2},&s=D/2,\\
 k^{s/D-1},& D/2<s<D .
 \end{cases}
\end{equation}
For every $s\ge D$ and each $k\ge2$, $\mathcal U_{D,s}(k)=1/2$.
\end{thm}

Theorems~\ref{t:radial} and \ref{t:power} refer to different sequences
of local sums on the same input class. The value $1/2$ concerns the
specific formula \eqref{e:Ak}. At $s=D$, even its failure can be witnessed
by translation-invariant couplings. The geometric construction will only
use the radial inequality, with no invariance of the actual couplings.

\section{Uniform subsets and the power-law transition}\label{s:uniform}
A fixed configuration on $S$ has the same normalized cost as the
average of its restrictions to $S\setminus\{i\}$, provided the
normalizations in \eqref{e:Ak} are used at both sizes. Indeed each site
survives with probability $(q-1)/q$ and each pair with probability
$(q-2)/q$. Restricting an optimum and then minimizing gives
\begin{equation}\label{e:increment}
 a_X(S)-\frac1q\sum_{i\in S}a_X(S\setminus\{i\})\ge0\qquad(q\ge3).
\end{equation}
Averaging yields $A_2\le A_3\le\cdots\le A_n=f$. The left side of
\eqref{e:increment} divided by $\binom nq$ is a fixed nonnegative
weight of $S$ beyond the pair term. The two bounds of \eqref{e:range}
also hold for $A_k$ after averaging the positive and negative bond sums
over the restrictions. Their difference is at most $1/2$, so
$0\le f-A_k\le1/2$.

\subsection{Comparison of quadratic minima}
We give two estimates in vector form for use also in the geometric proof.
Here the index set can be a set of blocks, and a state can be an
assignment to all the sites in a block. The estimates do not depend on
the number of such assignments.

\begin{lem}[Linearization]\label{l:lin}
Let $p$ and $q$ be probability vectors on a finite set. Each site $i$
has finitely many states, costs $h_i$ and Euclidean features $v_i$ of
norm at most one. Write $K_{ij}=K_{ji}^{\top}$ with $K_{ii}=0$ and let
\[
 G(p)=\min_x\left\{\sum_i p_i h_i(x_i)+
 \frac12\sum_{i,j}p_i p_j v_i(x_i)^\top K_{ij}v_j(x_j)\right\}.
\]
Then for $\phi_i(a)=\min_{x_i}(h_i(x_i)+v_i(x_i)^\top a)$,
\begin{equation}\label{e:lin}
 G(p)-G(q)\le
 \sup_{\norm{u_i}\le (p_i+q_i)/2}\sum_i(p_i-q_i)\phi_i((Ku)_i).
\end{equation}
\end{lem}
\begin{proof}
Fix a minimizing $q$-assignment, setting $y_i=q_iv_i$. Allow independent
randomization on the $p$ side with $z_i=p_i\E v_i$. The minimum is unchanged
since expectations average deterministic costs and point masses are admissible. The pair difference is
$(z-y)^\top K(z+y)/2$. Replace $(z+y)/2$ by the worst allowed $u$ before
minimizing over the single-site laws. More explicitly, if $\mu_i$ denotes
the trial law and $x^*$ the fixed assignment, the upper bound is
\[
 \min_{(\mu_i)}\ \max_{\norm{u_i}\le(p_i+q_i)/2}
 \left[\sum_i(p_i\E_{\mu_i}h_i-q_ih_i(x_i^*))
                      +(z-y)^\top Ku\right].
\]
The expression is affine in $u$ and in the list of laws separately.
Both domains are compact and convex, so the minimax theorem permits
interchanging the minimum and the supremum.
At fixed $u$ the $p$ side separates, and the fixed $q$ assignment costs at
least the sum of its corresponding site minima. This proves \eqref{e:lin}.
\end{proof}

\begin{lem}[Contraction]\label{l:contract}
In the notation of Lemma~\ref{l:lin},
for independent fair signs, fixed radii $r_j\ge0$, weights $w_a\ge0$ and any list of
indices $i(a)$, possibly repeated, one has
\begin{equation}\label{e:contract}
 \E_\epsilon\sup_{\norm{u_j}\le r_j}
 \sum_a\epsilon_a w_a\phi_{i(a)}((Ku)_{i(a)})
 \le \kappa\sum_j r_j\left(\sum_a w_a^2
                         \norm{K_{i(a)j}}_{\rm F}^2\right)^{1/2},
\end{equation}
where $\kappa=1$ for scalar features and $\sqrt3$ otherwise.
\end{lem}
\begin{proof}
Each $\phi$ is 1-Lipschitz. Averaging one sign with all other
terms denoted by $g$ gives
$\tfrac12\sup_{u,u'}[g(u)+g(u')+w(\phi(z)-\phi(z'))]$.
For a vector $\eta$ of independent fair signs,
$\norm{z-z'}\le\kappa\E|\eta^\top(z-z')|$ by the second and fourth
moments and interpolation, with equality for scalars. In fact, for $Z=\eta^\top(z-z')$,
$\E Z^4\le3(\E Z^2)^2$ and
$\E Z^2\le(\E|Z|)^{2/3}(\E Z^4)^{1/3}$. Move the
expectation outside the supremum and swap $u,u'$ to remove the absolute
value. This replaces the one term by $w\kappa\eta^\top z$. Iterate
independently, optimize the linear form and take second moments.
The squared norm of the resulting coefficient vector at $j$ has expectation
$\kappa^2\sum_a w_a^2\norm{K_{i(a)j}}_{\rm F}^2$ by independence.
\end{proof}

\subsection{A row estimate}
Define
\[
 R(J)=\frac1n\sum_{j=1}^n\left(n\sum_i J_{ij}^2\right)^{1/2}.
\]
For $2\le k\le n/2$ we claim
\begin{equation}\label{e:row}
 0\le f-A_k\le 3\sqrt{\frac{n}{(n-1)k}}\,R(J)+\frac1{2k}.
\end{equation}
Let $p$ be the uniform measure on $V$, $S$ a uniform $k$-subset and
$q$ the uniform measure on $S$. Apply Lemma~\ref{l:lin} with
$K=nJ$, $v_i(x_i)=x_i$. Draw $S'$ uniformly from the $k$-subsets
disjoint from $S$, and write $q'$ for its uniform measure. Then
\[
 p-q=(1-k/n)\E[q'-q\mid S].
\]
Move the expectation over $S'$ outside the supremum in \eqref{e:lin}
and enlarge the radii to $r_j=(p_j+q_j+q'_j)/2$. Pair the two sets by a
uniform bijection. Independent interchanges within the matched pairs
preserve the joint law and all the radii. Conditional on the initial
sets and pairing, a signed difference of the two sums results. Bound the
supremum of the difference by the sum of the two suprema and use
symmetry. By Lemma~\ref{l:contract} with scalar features,
\begin{equation}\label{e:swap}
 \E[G(p)-G(q)]\le
 2\E\sum_j\frac{r_j}k\sqrt{\sum_{i\in S}K_{ij}^2}
 \le 3\sqrt{\frac{n}{(n-1)k}}\,R(J).
\end{equation}
For the last step condition separately on $j\in S$, $j\in S'$ or
$j\notin S\cup S'$. In each case $r_j$ is fixed and
$S\setminus\{j\}$ is uniform of size at most $k$ in $V\setminus\{j\}$.
Apply Jensen's inequality to the square root and use $\E r_j=3/(2n)$.

We have $G(p)=f$. The ratio of the two pair multipliers in $G(q)$ and
$a_X(S)$ is $n(k-1)/(k(n-1))=1-(n-k)/(k(n-1))$.
Its distance from one is at most $1/k$.
The expected normalized absolute bond sum in $a_X(S)$ is at most $1/2$.
The difference of two minima is bounded in absolute value by the
supremum of the difference of their costs, proving \eqref{e:row}.

\begin{proof}[Proof of the upper bound in Theorem~\ref{t:profile}]
For $k>n/2$ use monotonicity and replace $k$ by $u=\lfloor n/2\rfloor$.
If $u=1$, use the bound $1/2$. Erase bonds of magnitude greater than
$1/r$ in the comparison matrix. At most $r$ entries in any row are
erased. Both $f$ and $A_k$ change by at most $F_n(r)/2$, the latter
by the inclusion probabilities. The remaining matrix $J'$ has
$R(J')\le\sqrt{n/r}$, giving \eqref{e:upper}. No bonds are erased in
the definition of $A_k$.
\end{proof}

\subsection{Proof of Theorem~\ref{t:power}}
Write $a=s/D$. For $s<D$ the normalization in \eqref{e:power} is
comparable to $N^{D-s}$. A ball of radius $r$ contains a number
of sites comparable to $r^D$ for $1\le r\le N/2$. Hence the sorted
majorant $b_{(\ell)}$ satisfies
\begin{equation}\label{e:sortpower}
 b_{(\ell)}\asymp_{D,s} n^{a-1}\ell^{-a},\qquad 1\le\ell<n.
\end{equation}
These estimates follow, for instance, by summing the shell counts
$(2r+1)^D-(2r-1)^D$ for $r<N/2$ and treating the possible terminal
shell separately.

\step{Subcritical upper estimates}
Let $n>k$, $u=\min(k,\lfloor n/2\rfloor)$ and
$q=\lfloor n/u\rfloor$. For $k$ large we have $u\ge k/2$.
Clip the magnitude of each bond at $b_{(q)}$ in a comparison matrix,
preserving its sign. By the argument for \eqref{e:upper} the cost of
this comparison in the error is at most
$C(q/n)^{1-a}$. In the clipped matrix the sum of squares in a row
is bounded by
\[
 C n^{2a-2}
 \left(q^{1-2a}+\sum_{\ell>q}^{n-1}\ell^{-2a}\right)
 \le C' n^{2a-2}
 \begin{cases}
 n^{1-2a},&a<1/2,\\
 1+\log(n/q),&a=1/2,\\
 q^{1-2a},&a>1/2 .
 \end{cases}
\]
Inserting this estimate in \eqref{e:row} gives the three upper
bounds in \eqref{e:sharp}.

\step{Matching lower estimates}
Choose $N$ minimal with $n=N^D\ge2k$, so $n\asymp_D k$.
Set $b_{ij}=g_N(r_{ij})$. Independently place each site in $P$ with
probability $1/2$ and put $U=V\setminus P$. Use only the cross bonds,
with $J_{ij}=b_{ij}$ across the partition. Take
\[
 c_j=-1\quad(j\in P),\qquad
 c_i=-\sum_{j\in P} b_{ij}\quad(i\in U).
\]
In the full system one may set every bit in $P$ to one without
increasing the energy. The effective field at every $i\in U$ then
vanishes. In a restricted system keep the bits in $P\cap S$ at one
as a trial and minimize over $U\cap S$. Conditional on $i\in S$, write
\[
 Z_i=\sum_{j\in P}b_{ij}
 \left(\frac{n-1}{k-1}\one_{\{j\in S\}}-1\right)
 \quad(i\in U).
\]
The conditional mean is zero. The shifted site constants have the
correct mean under sampling and $\E(-Z_i)_+=\E|Z_i|/2$ under this
conditioning. Consequently
\begin{equation}\label{e:pin}
 f-A_k\ge\frac1{2n}\sum_{i\in U}\E[|Z_i|\mid i\in S].
\end{equation}
For any list $(z_j)$ the expectation of $|\sum_{j\in P}z_j|$ is at
least $\frac12\E_\epsilon|\sum_j\epsilon_jz_j|\ge
(\sum_j z_j^2)^{1/2}/(2\sqrt3)$, by symmetry and the moment argument in
Lemma~\ref{l:contract}. Average \eqref{e:pin} over the partition.
The factor from $i\in U$ is $1/2$. Keeping only the coordinates
$j\notin S$ in the Euclidean norm and applying Jensen's inequality to
the norm of the masked vector gives
\[
 \E_P(f-A_k)\ge
 \frac{1}{8\sqrt3}\frac{n-k}{n-1}
 \left(\sum_{j\ne i} b_{ij}^2\right)^{1/2}.
\]
The last row norm is independent of $i$. Equation~\eqref{e:sortpower}
and $n\asymp_D k$ give the three required orders.

\step{Critical and summable powers}
Take $J_{ij}=g_N(r_{ij})$ and $c_i=-1$ at every site. The
all-one configuration minimizes the full cost, so $f=1/2$. Fix $k$ and
take $R_N=\lfloor N/\log N\rfloor$. The probability that a uniform
$k$-set contains a pair at distance at most $R_N$ is
$O_D(k^2(R_N/N)^D)$. On this event the all-zero trial gives
$a_X(S)\le1$. Off the event the all-one trial uses only the tail of
the interaction. Its unconditional expected tail contribution is
$\frac12\sum_{j:r_{ij}>R_N}g_N(r_{ij})$. Thus
\[
 0\le A_k\le O_D(k^2(R_N/N)^D)
      +\frac12\sum_{j:r_{ij}>R_N}g_N(r_{ij}) .
\]
For $s=D$ the tail is $O_D((1+\log\log N)/\log N)$.
For $s>D$ it is $O_{D,s}(R_N^{D-s})$. Both tend to zero. The universal
upper bound $1/2$ proves the last assertion of Theorem~\ref{t:power}.
\hfill$\square$

\begin{rem}
The last example has a known minimizing configuration. It illustrates
the loss caused by reoptimizing on a uniform subset, even in the absence
of frustration. It cannot prove a lower bound for all local sums.
\end{rem}

\subsection{The two-site formula on a ring}
For the same all-positive example let $D=1$ and $N=2M+1$. With
$H_{M,s}=\sum_{r=1}^M r^{-s}$, the optimum on a pair at distance $r$
is the lesser of the cost of occupying both sites and that of occupying
one. There are $N$ pairs at each distance. Consequently
\begin{equation}\label{e:ring}
 A_2=\frac12\sum_{r=1}^M\min\left\{\frac1M,
                            \frac{r^{-s}}{H_{M,s}}\right\}.
\end{equation}
For $s=1$ split the sum at $q=\lfloor M/H_{M,1}\rfloor$. This gives
\[
 A_2=\frac12\left(\frac qM+1-\frac{H_{q,1}}{H_{M,1}}\right)
     =\frac{1+\log\log M+o(1)}{2\log M}.
\]
Thus the large-volume limiting error can be difficult to detect from
moderate sizes alone. Fig.~\ref{f:ring} shows the exact finite-sum
dependence on size for three powers.
\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=.475cm,y=8.6cm,font=\small]
 \foreach \y in {0.1,0.2,0.3,0.4,0.5}{
  \draw[black!24,line width=.35pt] (0,\y)--(20,\y);
  \draw[black!78] (-.14,\y)--(0,\y) node[left=2pt] {$\y$};
 }
 \draw[black!85] (0,.5)--(0,0)--(20,0);
 \node[left=2pt] at (0,0) {$0$};
 \foreach \x in {0,4,8,12,16,20}{
   \draw (\x,0)--(\x,-.008) node[below=2pt] {$\x$};
 }
 \node at (10,-.090) {$\log_2 M$};
 \node[rotate=90] at (-2.1,.25) {$f-A_2$};
 \draw[black!65,densely dashed,line width=.85pt] plot coordinates {
   (0,0.000000000) (1,0.042893219) (2,0.056542128) (3,0.073793615)
   (4,0.086222484) (5,0.096276870) (6,0.103980520) (7,0.109779785)
   (8,0.114051487) (9,0.117164848) (10,0.119412059) (11,0.121024820)
   (12,0.122177078) (13,0.122997843) (14,0.123581227) (15,0.123995256)
   (16,0.124288778) (17,0.124496709) (18,0.124643929) (19,0.124748124)
   (20,0.124821849)
 };
 \fill (2,0.056542128) circle[radius=.85pt];
 \fill (4,0.086222484) circle[radius=.85pt];
 \fill (6,0.103980520) circle[radius=.85pt];
 \fill (8,0.114051487) circle[radius=.85pt];
 \fill (10,0.119412059) circle[radius=.85pt];
 \fill (12,0.122177078) circle[radius=.85pt];
 \fill (14,0.123581227) circle[radius=.85pt];
 \fill (16,0.124288778) circle[radius=.85pt];
 \fill (18,0.124643929) circle[radius=.85pt];
 \fill (20,0.124821849) circle[radius=.85pt];
 \node[anchor=west] at (20,0.124821849) {$s=1/2$};
 \draw[black,line width=.85pt] plot coordinates {
   (0,0.000000000) (1,0.083333333) (2,0.115000000) (3,0.150952694)
   (4,0.183118950) (5,0.210060778) (6,0.233619508) (7,0.253814488)
   (8,0.271219304) (9,0.286278369) (10,0.299382403) (11,0.310863258)
   (12,0.320994950) (13,0.329998785) (14,0.338053460) (15,0.345303403)
   (16,0.351865895) (17,0.357836758) (18,0.363294859) (19,0.368305595)
   (20,0.372923609)
 };
 \fill (2,0.115000000) circle[radius=.85pt];
 \fill (4,0.183118950) circle[radius=.85pt];
 \fill (6,0.233619508) circle[radius=.85pt];
 \fill (8,0.271219304) circle[radius=.85pt];
 \fill (10,0.299382403) circle[radius=.85pt];
 \fill (12,0.320994950) circle[radius=.85pt];
 \fill (14,0.338053460) circle[radius=.85pt];
 \fill (16,0.351865895) circle[radius=.85pt];
 \fill (18,0.363294859) circle[radius=.85pt];
 \fill (20,0.372923609) circle[radius=.85pt];
 \node[anchor=west] at (20,0.372923609) {$s=1$};
 \draw[black!75,dash dot,line width=.85pt] plot coordinates {
   (0,0.000000000) (1,0.119398063) (2,0.174221400) (3,0.226266355)
   (4,0.270862137) (5,0.311085156) (6,0.345139147) (7,0.373735369)
   (8,0.397391564) (9,0.416847300) (10,0.432763100) (11,0.445740839)
   (12,0.456290937) (13,0.464844286) (14,0.471763152) (15,0.477348777)
   (16,0.481850014) (17,0.485471556) (18,0.488381108) (19,0.490715599)
   (20,0.492586492)
 };
 \fill (2,0.174221400) circle[radius=.85pt];
 \fill (4,0.270862137) circle[radius=.85pt];
 \fill (6,0.345139147) circle[radius=.85pt];
 \fill (8,0.397391564) circle[radius=.85pt];
 \fill (10,0.432763100) circle[radius=.85pt];
 \fill (12,0.456290937) circle[radius=.85pt];
 \fill (14,0.471763152) circle[radius=.85pt];
 \fill (16,0.481850014) circle[radius=.85pt];
 \fill (18,0.488381108) circle[radius=.85pt];
 \fill (20,0.492586492) circle[radius=.85pt];
 \node[anchor=west] at (20,0.492586492) {$s=3/2$};
\end{tikzpicture}
\caption{Two-site error on a ring of $2M+1$ sites. Lines join the errors $1/2-A_2$ computed from
\eqref{e:ring} for powers of two. The dashed, solid and dash-dotted curves
correspond to $s=1/2$, $1$ and $3/2$, respectively. Dots mark positive even values
of $\log_2 M$. At $s=1$ the error tends to $1/2$ only logarithmically}
\label{f:ring}
\end{figure}

\section{A lower bound with regular, strictly positive couplings}\label{s:code}
To prove \eqref{e:lower} we construct two distributions of the input
$X$ with identical distributions of $X_S$ for every $|S|\le k$.
For any such pair $\pp,\qq$ with finite supports, linearity gives
\begin{equation}\label{e:dualweak}
 \sup_X |f(X)-L_k(X)|\ge
 \tfrac12\left|\E_\pp f-\E_\qq f\right|.
\end{equation}
The laws will be uniform on two translates of a binary code before
encoding. The energy will measure distance to that code. For clarity
we give the construction for any $n\ge Lk$.

\subsection{Local independence}

\begin{lem}[Two cosets]\label{l:code}
For any integer $v\ge2$ there is a binary matrix $M$ with $m=4v$ rows
and $3v$ columns, three ones per row and four per column, such that
every set of at most $v/A$ rows is independent over $\mathbb F_2$.
There are two laws of $\beta\in\mathbb F_2^m$ agreeing on every such set.
Under one law $\dist(\beta,\im M)=0$. The other
has distance at least $m/64$, in Hamming distance.
\end{lem}

\begin{proof}
Use three groups of $v$ columns. In each of four layers of $v$ rows
match the rows to each group by independent uniform permutations.
For a specified set of $u\le v/A$ rows to sum to zero, $u$ must be
even and the column labels in each group must admit a pairing by equality.
There are at most $u^{u/2}$ pairings per group. For one pairing, reveal
the labels pair by pair. Conditional on earlier exposures and the first
member, the second has probability at most $1/(v-u)$ of agreeing,
or zero if in the same layer. By a union bound the probability of
any such dependence of size $u$ is at most
\[
 \binom{4v}{u}\left(\frac u{v-u}\right)^{3u/2}
 \le \left(4e\,2^{3/2}\sqrt{u/v}\right)^u\le (1/4)^u.
\]
Summing over $u\ge2$ gives less than one. This gives a choice of $M$ as required. The image code $C=\im M$ has size at
most $2^{3m/4}$. The union of radius $\lfloor m/64\rfloor$ balls around
it has size at most $2^{m(3/4+H_2(1/64))}<2^m$, where $H_2$ is binary
entropy. The ball bound follows by weighting the binomial sum with a
Bernoulli parameter $1/64$. Choose $\omega$ outside the union. The uniform
laws on the image and on its translate by $\omega$ have the claimed
distances. Row independence makes each indicated projection uniform.
\end{proof}

\subsection{Two quadratic implementations}
For the three bits $x_a,x_b,x_c$ in row $e$ introduce two private bits
$y_e,z_e$ and the penalty
\[
 P_e=(x_a+x_b+x_c+2y_e+z_e-3)^2.
\]
All bits below are ordinary integers in the energy, with addition
modulo two used only for the code. The identity $x^2=x$ reduces the
square to a quadratic polynomial. For fixed $z_e$, minimizing in $y_e$ gives zero
if $x_a+x_b+x_c+z_e$ is odd and one otherwise. This follows by checking
the five sums $0,\ldots,4$. All cross coefficients are positive. The
penalty is invariant under complementing all bits.

\step{Varying fields (F)}
Use $\sum_e(P_e+\eqbit{z_e}{\beta_e})$ on $11v$ sites. Here $\eqbit{x}{y}=1-x-y+2xy$.
The equality term charges one for failing to set $z_e=1-\beta_e$. After minimizing the
private bits the objective is the number of violated equations
$Mx=\beta$ over $\mathbb F_2$. The only variable data are a constant
offset and the fields on $z_e$. The field of each such bit involves
just one coordinate of $\beta$.

\step{Varying bonds (B)}
Add three bits $w_e,u_e,v_e$ per equation, using $23v$ sites in all
(the letter $v_e$ denotes a bit). In addition to $\sum_e P_e$ include
\begin{equation}\label{e:sync}
 \frac4m\sum_{e,g=1}^m \eqbit{u_e}{v_g}
 +\sum_e
 \begin{cases}
 \eqbit{z_e}{u_e}+\eqbit{w_e}{v_e},&\beta_e=0,\\
 \eqbit{z_e}{v_e}+\eqbit{w_e}{u_e},&\beta_e=1 .
 \end{cases}
\end{equation}
Suppose the nearer of the two patterns $u\equiv t,v\equiv1-t$ differs
in $d\le m$ bits, $a$ in the first group and $b$ in the second.
The number of equal pairs in the first term is $md-2ab\ge md/2$.
Repair eliminates a cost at least $2d$ and increases the remaining
cost by at most $d$. Thus at a minimum the pattern is exact.
Global complementation lets us take $t=0$ in the joint optimization.
Each $w_e$ avoids its penalty and the charge involving $z_e$ reduces
to (F). Thus the joint minimum is $\dist(\beta,\im M)$.
Equivalently, if $x$ is held fixed the reduced cost is
$\min(h,m-h)$ for $h$ the Hamming weight of $Mx-\beta$. Complementing
all the original bits exchanges $h$ and $m-h$, since every row of $M$
has odd weight.
All constant terms and fields in this version are independent of $\beta$,
because $\eqbit{x}{y}=1-x-y+2xy$. An entire incident row reveals
at most one $\beta_e$.

\subsection{Regularization, arbitrary sizes and dilution}
In either version the sum $d_i$ of the quadratic cross coefficients
at a site is at most $40$, independently of $\beta$. Indeed an original
bit contributes $4\cdot 2(1+1+2+1)=40$, a $y$ contributes $16$, a
$z$ at most $12$, a $w$ contributes $2$, and each reference bit at most
$10$. The following steps preserve the difference of the two ground
energies up to known factors.

\begin{enumerate}[label=\arabic*.,leftmargin=1.55em,itemsep=3pt]
\item Take the objective $H(x)+H(1-x')$ on two copies. For each site
add $(48-d_i)\eqbit{x_i}{x'_i}/2$. The minimum doubles, attained at
$x'=1-x$ for an optimizing $x$. The new row sums are $48$.
The doubled size $N_0$ is $22v$ or $46v$. In case (B) complement
symmetry gives precisely the field $-24$ at every site.
\item Set $v=Ak$, $n\ge92v$ and $t=\lfloor n/(92v)\rfloor$. Replace
each site by $t$ twins. Copy its field to each twin, multiply the constant
by $t$, and replace a bond of strength $w$ by $t^2$ cross bonds of strength $w/t$.
The energy divided by $t$ is the old multilinear objective in the
fractions of ones. Its minimum on the cube is at a corner by successive
coordinate minimization. Thus the minimum is multiplied by $t$ and can
be attained with exactly half the new bits one.
\item Pad with $r_0=n-tN_0\ge n/2$ sites carrying the sum of all equality
penalties among them times $24/(r_0-1)$. This preserves row sums, adds
the same minimum on both sides and permits a combined assignment with
counts differing by at most one.
\item Put $\lambda=F_n(t)$. Multiply everything by $\lambda/64$ and
add a complete background $\lambda\sum_{i<j}\eqbit{x_i}{x_j}/[8(n-1)]$.
For $b$ occupied sites the number of equal pairs is
$\binom b2+\binom{n-b}2$, minimized by the balanced assignment already
available. The minimum of the new term thus adds exactly. Each final row sums to $\lambda$, with
\begin{equation}\label{e:floor}
 \frac{\lambda}{4(n-1)}\le J_{ij}\le
 \frac{48\lambda}{64t}+\frac{\lambda}{4(n-1)}\le\frac{\lambda}{t}.
\end{equation}
Here $r_0-1\ge t$. Case (B) now has the uniform field $-\lambda/2$.
For $s\le t$, the top-$s$ mass is at most $sF_n(t)/t\le F_n(s)$.
For $s\ge t$, use the row sum. Thus all data are admissible.
\end{enumerate}

Any $k$ labelled sites, even with their incident rows, depend on at most
$k$ coordinates of $\beta$. The public data in case (F) may include
the whole matrix. The omitted constant and the sum of field minima
are in fact fixed separately. In (B) this follows from complement
symmetry and the fixed number of equality terms. In (F) the two charges
$\eqbit{z_e}{\beta_e}+\eqbit{1-z'_e}{\beta_e}$ have combined constant
one and opposite linear coefficients. After doubling, all fields are
$-24$ up to these opposite deviations of size one. All remain negative
after scaling when $\lambda>0$, and their sum is fixed.
Thus the expectation of every local sum agrees while the difference
in expectations of $f$ is at least
\begin{equation}\label{e:sep}
 \frac{\lambda}{64n}\,2t\,\frac{4v}{64}
 =\frac{\lambda t v}{512n}\ \ge\ \frac{\lambda}{94208}>
 2^{-17}\lambda \qquad(\lambda>0).
\end{equation}
This uses $t\ge n/(184v)$. The worst absolute error is at least
half the separation. For a pointwise lower or upper estimate the full
separation applies. If $\lambda=0$ the bound is trivial. This proves
\eqref{e:lower}. The same argument applies to a decision tree
adaptively reading at most $k$ sites and their incident rows, since the law of every root-to-leaf transcript
agrees. It does not allow arbitrary joint processing of an unlimited
number of different queries.

\step{Consequences}
Consider $F_n(r)=1$ for $r\ge1$ and $n=Lkt$. With $t=1$
the lower bound persists at the linear order $k=n/L$.
With $t\to\infty$ every bond lies in $[1/(4(n-1)),1/t]$ and the row
sums equal one, now with $k/n\to0$. These two regimes are distinct. Case (B) is a regular weighted Max-Cut problem
up to constant and scale. Indeed $c_i=-1/2$ in (B) gives
$H_X(x)=-\frac12\sum_{i<j}J_{ij}\one_{\{x_i\ne x_j\}}$.

\subsection{An obstruction with spatially uniform row masses}
One can impose a stronger spatial condition in every fixed dimension
$D$. Work at $\lambda=1$, take $k=L^{D-1}h^D$ for an integer
$h\ge2$, and first perform padding at size $p=Lk=(Lh)^D$. Make $t=T^D$
twins only after padding, including the padding sites, and then add
the complete background. This order still gives the same minimum
separation, since the padded size is even, the multilinear argument
applies to the entire padded instance and a balanced optimum lifts.
Tile the periodic lattice of side $TLh$ by $T^D$ cubes of side $Lh$.
Put one copy of each of the $p$ types in every tile in the same order.
Each row of the scaled part before the background places exactly
$3/(4T^D)$ of its weight in each tile, including the tile of its own site.
For every axis-parallel periodic box $Q$ of lattice sites one has
\begin{equation}\label{e:spatial}
 \sup_i\left|\sum_{j\in Q}J_{ij}-\frac{|Q|}{n}\right|
 \le\frac{2D}{T}+\frac1{4(n-1)},\qquad n=pT^D.
\end{equation}
Indeed at most $2D T^{D-1}$ tiles are partially covered. Fully covered
tiles contribute the exact corresponding proportion of the scaled part.
The background differs from the uniform quarter only by the omitted
diagonal. Thus as $T\to\infty$ even the strongest entry vanishes,
and every row gives asymptotically uniform mass to every macroscopic
box. Taking also $h\to\infty$ retains the constant local error obstruction.
The estimate concerns spatial boxes, not all vertex subsets. It imposes
no pointwise decreasing bound with bounded radial mass.

\subsection{Completion of the criterion}
\begin{proof}[Conclusion of the proof of Theorem~\ref{t:profile}]
Assume \eqref{e:iff}. For $n>k$ set $r=\lfloor\delta(n-1)\rfloor$ with
$\delta\in(0,1)$ fixed. For large $k$, $r\ge\delta n/3$ and $u\ge k/2$.
Apply \eqref{e:upper}, let $k\to\infty$, then let $\delta\downarrow0$.
This gives \eqref{e:typical}, which implies \eqref{e:best} by admissibility.
Conversely, take $\delta=1/(Lk)$. For $n<Lk$ the argument of $F_n$ is zero.
For $n\ge Lk$ use monotonicity and \eqref{e:lower}. Letting $k\to\infty$
and using monotonicity in $\delta$ proves \eqref{e:iff}.
\end{proof}

\begin{cor}\label{c:growing}
Along any sequence $k\to\infty$ with $k=o(n)$, $e_{n,k}\to0$ if and
only if $F_n(\lfloor n/k\rfloor)\to0$. In particular, under the row
sum bound and the additional cap $|J_{ij}|\le a_n/n$, the condition
along such a sequence is $a_n=o(k)$. Uniform convergence over all
sizes for this class is equivalent to $\sup_n a_n<\infty$.
\end{cor}
\begin{proof}
For necessity, $\lfloor n/(Lk)\rfloor\ge n/(2Lk)$ eventually.
Concavity bounds $F_n(\lfloor n/k\rfloor)$ by $2L$ times the profile
in \eqref{e:lower}. Conversely use $r=\lfloor Mn/k\rfloor$ for fixed
$M>1$ in \eqref{e:upper}. Concavity makes the profile term vanish,
and the remaining limsup is at most $3\sqrt{2/M}$. Let $M\to\infty$.
For the cap take $F_n(r)=\min(1,a_n r/n)$. Apply the sequence criterion
and then \eqref{e:iff}, noting that an unbounded sequence $a_n$ has
an unbounded subsequence with $n\to\infty$.
\end{proof}

The qualifier concerning placement is essential. A matrix supported on
a matching can be treated exactly with pairs if that matching is given.
A less immediate example is furnished by \eqref{e:power} with $s=D$.
Let $F_n$ be the partial sums of a sorted row of that majorant. The
shell count used in Section~\ref{s:uniform} gives
\begin{equation}\label{e:halfmass}
 \sum_{j:\,r_{ij}\le N^\gamma}g_N(r_{ij})\longrightarrow\gamma
 \quad(0<\gamma<1).
\end{equation}
Indeed the shell contribution before normalization is
$D2^D/r+O_D(r^{-2})$ for $1\le r<N/2$. A vanishing fraction of
the row therefore carries a nonvanishing mass. The class allowing
arbitrary placements under this profile fails \eqref{e:iff}. The
following construction exploits the additional geometric information
in \eqref{e:radclass}.

\section{Sampling nested partitions}\label{s:scale}
A single fixed sample size at every scale would use an increasing
number of variables as the box grows. We instead sample a bounded
number of scales. On the sampled hierarchy we replace the minimization
over all the sites by an optimization over a random tree. Both operations
yield lower bounds in expectation. The estimates below are independent
of the original number of scales.
\subsection{An estimate independent of the number of partitions}
A nested list of partitions $\cP_1,\ldots,\cP_H$ is ordered
from coarse to fine, with repetitions allowed. Let $B_\ell(i)$ be the
block of $i$ in $\cP_\ell$. Suppose a public $W>0$ and probability
weights $\alpha_\ell$ give
\begin{equation}\label{e:nested}
 |J_{ij}|\le W\sum_{\ell=1}^H\alpha_\ell
 \frac{\one_{\{j\in B_\ell(i)\}}}{|B_\ell(i)|}.
\end{equation}
When $W=0$ there is nothing to estimate. The public structure determines
the split of each bond across scales, proportionally to the terms on the
right. Thus $J=W\sum_\ell\alpha_\ell M_\ell$, with symmetric zero-diagonal
matrices $M_\ell$, supported on the indicated blocks and bounded there by
$1/|B_\ell(i)|$ in absolute value. Zero denominators have zero entries.
Use the normalized inner product $\ip{x}{y}=n^{-1}\sum_i x_i y_i$ and its induced norm for functions on $V$.

\begin{thm}[Bound independent of hierarchy depth]\label{t:hier}
Let \eqref{e:nested} hold. For every power of two $m\ge2$ and
integer $d\ge2$, there is a finitely supported random choice of a
subset $S$, $|S|\le d^m$, and of a continuous function $Y$ of $X_S$.
The choice is independent of $X$ within the given bounds. Its value satisfies
\begin{align}
 |Y|&\le 1+mW,\qquad
 0\le f-\E Y\le W\left(R_m+\frac{6m(m+1)}{\sqrt d}\right), \label{e:hier}\\
 R_m&=\frac{4+4\sqrt{e\lceil\ln(e m^2)\rceil}\log_2 m}{\sqrt m}.
 \label{e:rate}
\end{align}
Taking $d=m^5$ gives uniform convergence for bounded $W$, regardless of $H$.
\end{thm}

The first step reduces the number of scales, while the second reduces
the number of sites at those scales. A direct union bound over the
original sites would make the first step depend on $n$.

\subsection{Sampling the scales}
For the next lemma the indices refer to an ordered list of length $m$,
possibly with repeated matrices. The list need not include all the
original partitions.

\begin{lem}[A uniform sign bound]\label{l:sign}
For any $m$ matrices satisfying the above block bounds in nested order,
and independent fair signs,
\begin{equation}\label{e:sign}
 \E\sup_{\norm{x}_\infty\le1}
 \left|\sum_{\ell=1}^m\epsilon_\ell\ip{x}{M_\ell x}\right|\le mR_m.
\end{equation}
\end{lem}
\begin{proof}
Each $M_\ell$ has operator norm at most one by the absolute row and
column bounds. Its restriction to a block has squared Frobenius norm
at most one. In each block retain the eigenvectors with eigenvalues
of absolute value greater than $1/\sqrt m$. There are at most $m$ such
vectors per block. At index $a$ let $V_a$ be the direct sum over
$B\in\cP_a$ of the spans of all retained vectors from levels $\ell\le a$
restricted to $B$ from its respective ancestor. Let $\Pi_a$ be the
orthogonal projection onto $V_a$ and $\Pi_0=0$. Each generating vector at level $a-1$ is the sum of its restrictions to the children.
Hence $V_{a-1}\subseteq V_a$ and the rank on each current block
is at most $m^2$.

Put $x_a=\Pi_a x$ and $Q_\ell(y)=\ip{y}{M_\ell y}$. The retained
spectral part of $M_\ell$ has the same quadratic form on $x$ and
$x_\ell$. Its remainder has norm at most $m^{-1/2}$. Hence
$|Q_\ell(x)-Q_\ell(x_\ell)|\le 2/\sqrt m$ for $\norm{x}_\infty\le1$.
We now telescope the \emph{full} form
\[
 Q_\ell(x_\ell)=\sum_{a=1}^\ell
       [Q_\ell(x_a)-Q_\ell(x_{a-1})].
\]
The sum of the absolute contributions with $a=\ell$ is at most
$2\sum_\ell\norm{x_\ell-x_{\ell-1}}\le2\sqrt m$, since the projection
increments are orthogonal.

For $a<\ell$, split $\{1,\ldots,m\}$ recursively into equal halves.
Each pair belongs to exactly one split with $a$ in the left interval
$I=(b,c]$ and $\ell$ in the right interval $J=(c,c+h]$ of length
$h=c-b$. Put $S_J=\sum_{\ell\in J}\epsilon_\ell M_\ell$.
The signed sum over the rectangle $I\times J$ is exactly
\[
 \ip{x_c-x_b}{S_J(x_c+x_b)}.
\]
For $t=b,c$ with $t>0$, both $S_J$ and $\Pi_t$ preserve the blocks
of $\cP_t$. Let
\[
 Z_{J,t}^2=\sum_{B\in\cP_t}\frac{|B|}{n}
       \norm{(S_J\Pi_t)|_B}_{\op}^2,\qquad Z_{J,0}=0.
\]
Then $\norm{S_Jx_t}\le Z_{J,t}$ simultaneously for all
$\norm{x}_\infty\le1$. This estimate uses the partition at $t$
separately for each argument. The norm of a coarse projection on an
individual finer block need not be bounded by that block's mass.

To bound the expectation, restrict the domain on each block to the
range of $\Pi_t$ there, of dimension at most $m^2$. The maps
$T_\ell$ from this domain into the whole block have norm at most one.
For $T=\sum_{\ell\in J}\epsilon_\ell T_\ell$ and integer $p\ge1$,
\[
 \E\norm T_{\op}^{2p}\le \E\operatorname{tr}[(T^*T)^p]
 \le m^2 (2p)^p h^p.
\]
Indeed terms survive only with even index counts. Pair the $2p$ positions
in at most $(2p)^p$ ways, give each pair one of $h$ labels and use the
domain dimension to bound each trace in absolute value. Taking
$p=\lceil\ln(e m^2)\rceil$ yields $\E Z_{J,t}^2\le 2eph$.
At one split depth the left intervals are disjoint, so
$\sum_I\norm{x_c-x_b}^2\le1$ by orthogonality. By Cauchy--Schwarz,
the expected supremum of the sum of absolute rectangle contributions at
that depth is bounded by
\[
 \left(\sum_{I,J}\E(Z_{J,c}+Z_{J,b})^2\right)^{1/2}
 \le \sqrt{(m/(2h))\,8eph}=2\sqrt{epm}.
\]
Adding the $\log_2 m$ depths and the first two errors proves
\eqref{e:sign}, with slack in \eqref{e:rate}.
\end{proof}

\step{Drawing scales}
Draw $m$ independent indices $I_a$ with probabilities $\alpha_\ell$.
Use the matrix $J^{[m]}=(W/m)\sum_{a=1}^m M_{I_a}$. Write $f^{[m]}$
for the new minimum per site, retaining the same shifted fields.
Minimizing after sampling gives $\E f^{[m]}\le f$. For the reverse estimate
use the supremum of the energy difference over assignments. Replace
the true matrix average by an independent copy $I'_a$ inside this
supremum, using Jensen's inequality. Independent exchanges of $I_a,I'_a$
insert fair signs. In particular,
\[
 f-\E f^{[m]}\le \frac{W}{2m}\E\sup_{\norm{x}_\infty\le1}
 \left|\sum_{a=1}^m\epsilon_a
 \ip{x}{(M_{I'_a}-M_{I_a})x}\right|.
\]
Split the two signed sums. Conditional on either list,
sort it by refinement and apply Lemma~\ref{l:sign}. The two sums cancel
the factor $1/2$ in the quadratic form. This proves
\begin{equation}\label{e:scale}
 0\le f-\E f^{[m]}\le WR_m .
\end{equation}

\subsection{Sampling the children of each block}\label{s:prune}
\begin{lem}[Independent sampling within groups]\label{l:group}
In Lemma~\ref{l:lin}, partition the sites into groups $a$ of masses
$P_a>0$. Draw $d\ge2$ sites independently with replacement in each group
with probabilities $p_i/P_a$. Each occurrence has mass $P_a/d$.
Give each occurrence its own state and keep $K_{ii}=0$ between
repeats of the same label. For pairs of different occurrences within
one group multiply the interaction by $d/(d-1)$. Between distinct groups
leave the interaction matrix unchanged.
Let $\widehat G$ be the resulting minimum. If
\[
 \norm{K_{ij}}_{\rm F}\le B_{ab}\quad(i\in a,j\in b),\qquad
 B_{ab}=B_{ba}\ge0,\qquad \Gamma=\max_b\sum_a P_aB_{ab},
\]
then
\[
 0\le G(p)-\E\widehat G
 \le (3\sqrt3/\sqrt d+1/(2d))\Gamma\le6\Gamma/\sqrt d.
\]
\end{lem}
\begin{proof}
Restrict any minimizing assignment to the sampled occurrences. Expected
cost is unchanged, including for a pair within one group since it has
$d(d-1)$ ordered sample positions. For the other direction omit the
factor $d/(d-1)$ temporarily. The minimum is $G(q)$ for the empirical
mass vector $q$. Holding all other labels fixed, occurrences of a
repeated label have identical linear costs per mass and no mutual
interaction, so one can assign them the same state without loss.
Restoring the factor changes any cost by at most
$\sum_a P_a^2B_{aa}/(2d)\le\Gamma/(2d)$.

For $G(q)$ introduce independent draws $q'$ and use
$p-q=\E[q'-q\mid q]$ in \eqref{e:lin}. Enlarge the radii to
$r_i=(p_i+q_i+q'_i)/2$ and swap the two draws independently at each
position. Split the two sums. For $j$ in group $b$ the square root in
\eqref{e:contract}, with $w=P_a/d$ per position, is at most
$(\sum_a P_a^2 B_{ab}^2/d)^{1/2}\le\Gamma/\sqrt d$.
Since $\sum r_i=3/2$, this gives the asserted estimate.
\end{proof}

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 edge/.style={line width=.52pt,draw=black!72},
 child/.style={rectangle,draw=black!85,minimum width=1.0cm,minimum height=.54cm,fill=white,inner sep=2pt},
 leaf/.style={circle,draw=black!85,minimum size=.52cm,inner sep=0pt,fill=white},
 txt/.style={font=\small}]
 \foreach \x/\n in {0/1,7/2}{
  \begin{scope}[shift={(\x,0)}]
   \draw[edge] (0,1.08)--(-1.55,0)--(-2.35,-1.04);
   \draw[edge] (-1.55,0)--(-.75,-1.04);
   \draw[edge] (0,1.08)--(1.55,0)--(2.35,-1.04);
   \draw[edge] (1.55,0)--(.75,-1.04);
   \node[child,fill=white] at (0,1.08) {$B$};
   \node[child] at (-1.55,0) {$U$};
   \node[leaf] at (-2.35,-1.04) {$1$};
   \node[leaf] at (-.75,-1.04) {$2$};
  \end{scope}
 }
 \node[child] at (1.55,0) {$V$};
 \node[leaf] at (.75,-1.04) {$3$};
 \node[leaf] at (2.35,-1.04) {$3$};
 \node[txt] at (0,-1.80) {(a) Distinct child labels};
 \node[child] at (8.55,0) {$U$};
 \node[leaf] at (7.75,-1.04) {$2$};
 \node[leaf] at (9.35,-1.04) {$1$};
 \node[txt] at (7,-1.80) {(b) Repeated child label};
\end{tikzpicture}
\caption{Sampling twice at each level with $B=U\cup V$, $U=\{1,2\}$
and $V=\{3,4,5\}$. Boxes denote blocks and circles denote sampled sites
of mass $1/4$. In \textbf{a} the two occurrences of $3$ do not interact.
In \textbf{b} no bond joins the two copies of $U$. Sites $1$ and $2$
still interact within each copy}
\label{f:tree}
\end{figure}

\subsection{The sampled Hamiltonian}
\begin{proof}[Proof of Theorem~\ref{t:hier}]
Condition on the sorted $m$ scales, including repeats. Add the singleton
partition as level $m+1$. Level $1$ is the coarsest sampled partition.
Distinct coarsest blocks have no cross costs.
Choose one coarsest block proportionally to its size, and work with
the minimum per site inside it. This is unbiased for $f^{[m]}$.
The chosen root has mass one. At level $j$ each current parent copy
$a$ has mass $P_a$, with uniform conditional mass on its original sites.
Its children are the next partition's blocks, with probabilities
proportional to their sizes. A child is treated as a single site with
state the entire assignment on it. All internal energy is a one-site
term divided by the child's mass. For the pair terms, the feature of
a child $U$ is $(x_i/\sqrt{|U|})_{i\in U}$ and has norm at most one.
Apply Lemma~\ref{l:group} with the parent copies as groups. Each parent
is replaced by $d$ sampled child copies of equal mass $P_a/d$. The
following bookkeeping verifies that the bound is independent of the
original branching numbers.

\step{Internal terms}
In a parent copy of an original block $B$ of mass $P$, the energy
internal to it, before the next sampling, is $P/|B|$ times the original
sum of internal terms in the sampled-scale Hamiltonian. This holds at
the root. When a child of relative size $|U|/|B|$ is sampled, its
internal energy becomes a one-site term at the new mass $P/d$, proving
the same assertion for the next step. For different children $U,V$
of $B$ the matrix for the normalized features has entries
\[
 \frac{|B|}{P\sqrt{|U||V|}}\,J^{[m]}_{i l},\qquad i\in U,\ l\in V .
\]
Only ancestor scales through the current level can contribute, so
$|J^{[m]}_{i l}|\le W/|B|$. The Frobenius norm is at most $W/P$.

\step{Cross terms}
When two copies first separate at a parent of mass $P$, the kernel
multiplying their mass product and their two uniform conditional site
measures has entries $d|B|J^{[m]}_{i l}/((d-1)P)$ for distinct child
labels, and zero for repeated labels. Hence it has magnitude at most
$2W/P$. At later steps these copies belong to different groups.
The kernel is restricted to the respective descendant blocks,
without further inflation. The distinction between a copy and its
original label is illustrated in Fig.~\ref{f:tree}. In normalized features, dividing its entries
by the square root of the two child sizes gives a Frobenius bound
$2W/P$ as well. Explicitly, let $\mathcal L$ be the list of leaves, $p_a=d^{-m}$
their masses and $i_a$ their original site labels. For each pair of
leaves $a,b$, let $B$ denote their last common parent, of mass $P_B$.
Set $C_{ab}=0$ if their next two child labels coincide, and otherwise
set $C_{ab}=d|B|/((d-1)P_B)$. The sampled objective is
\begin{equation}\label{e:leaf}
 Y=\min_{z\in\{0,1\}^{\mathcal L}}
 \left\{\sum_{a\in\mathcal L}p_a h_{i_a}(z_a)
 +\sum_{a<b}p_ap_b C_{ab} J^{[m]}_{i_a i_b}z_az_b\right\}.
\end{equation}
Only the original pairs of final labels and the sampled tree occur
in this formula.
In particular the internal optimizations used in the proof are not
queries for values of large subproblems.

For a fixed current parent $b$ at step $j$, group all other parents by
their last common ancestor with $b$. For each ancestor of mass $P$ the
total mass in its group is at most $P$, giving at most $2W$ to the column
sum defining $\Gamma$. The current parent itself contributes at most
$W$. Thus $\Gamma\le 2jW$. The expected decrease at step $j$ is at most
$12jW/\sqrt d$. Summing over $j=1,\ldots,m$ gives the second term
in \eqref{e:hier}. At the final leaves at most $d^m$ original site labels
are needed. All leaf masses sum to one. The absolute pair contribution
from pairs first separating at one level is bounded by
$\sum_B (2W/P_B)P_B^2/2=W$, summing over masses of that level. Site costs
are in $[0,1]$, so the minimum $Y$ is bounded as claimed. Combine with
\eqref{e:scale}.
\end{proof}

\section{From nested partitions to the torus}\label{s:radial}

We construct a random hierarchy for the geometry in \eqref{e:radclass}.
The same random translation must be used at all scales. The cost of
discarding bonds at the block boundaries is controlled by the row sum.

\begin{prop}\label{p:radial}
Let $C_D^*=1+2^D+4^D$. For integers $b\ge1$, dyadic $m\ge2$ and
$d\ge2$ there is an observation $Y$ of at most $d^m$ sites with
$|Y|\le 1+m(3b)^DC_D^*$, whose bias satisfies
\begin{equation}\label{e:radial}
 |f-\E Y|\le\frac{D}{2b}+(3b)^D C_D^*
       \left(R_m+\frac{6m(m+1)}{\sqrt d}\right).
\end{equation}
Its sampling law depends only on the given majorant and the geometry.
\end{prop}

\begin{proof}
Let shell zero contain $r=1$ and shell $q\ge1$ contain
$2^{q-1}<r\le 2^q$, using only nonempty shells. Write $u_q=2^q$ and
$g_q^*$ for the largest envelope entry in the shell. Then
\[
 \sum_q u_q^D g_q^*\le C_D^*.
\]
The first two terms are at most $1+2^D$. For each $q\ge2$ the preceding
shell contains at least $(2^{q-2})^D$ sites, for example using offsets
in the positive orthant with each coordinate in $(2^{q-2},2^{q-1}]$.
These offsets are distinct on the torus since the current shell is
nonempty. The preceding shells are disjoint, and each of their weights
is at least $g_q^*$. This proves the bound.

Shift the origin uniformly on the torus. In each coordinate use the
partition of $0\le t<N$ by $\lfloor 2^s t/N\rfloor$, with $s$ the
largest nonnegative integer satisfying $2^s\le N/(b u_q)$, or zero
when no such integer exists. The product partitions are nested when
ordered from coarse to fine. Each block at shell $q$ has at most
$(3b u_q)^D$ sites, by integer rounding. For one coordinate of a pair
at distance at most $u_q$, the probability of separation is at most
$2^s u_q/N\le1/b$ when $s>0$, by counting the boundaries along a shortest
arc under the random shift. At $s=0$ it is zero. Thus an edge crosses
its assigned partition with probability at most $D/b$.

Remove just those crossing edges. The absolute change of the minimum
per site in expectation is at most $D/(2b)$ by the row bound.
All remaining entries satisfy \eqref{e:nested} with per-shell weights
$W\alpha_q=(3b u_q)^D g_q^*$ and $W\le(3b)^D C_D^*$. Conditional on
the shift, Theorem~\ref{t:hier} applies. This proves \eqref{e:radial}.
All selection probabilities depend only on public data. If desired,
one can use the actual shell split, taking a retained pair solely from
its own shell, since it satisfies that shell's bound. This also gives
a bounded observation at fixed accuracy. The random choice is finite,
and the function of the observed data at each outcome is continuous.
\end{proof}

\begin{rem}
Subtracting $D/(2b)$ from $Y$ gives a lower bound in expectation by
\eqref{e:hier} and the estimate for the discarded bonds. The argument
also applies to nonmonotone shell majorants when a public bound on
$\sum_q u_q^D g_q^*$ is known. One replaces $C_D^*$ by this bound.
\end{rem}

\subsection{Quantitative order}
Take $d=m^5$. For an order budget $k$, use the largest dyadic $m$ such
that $m^{5m}\le k$. For large $k$ it is of order $\log k/\log\log k$.
The parenthesis in \eqref{e:radial} is then
$O((\log\log k)^2/\sqrt{\log k})$. Choosing $b$ within one unit of
$(\sqrt{\log k}/(\log\log k)^2)^{1/(D+1)}$ yields the rate $\rho_D(k)$
for $\E Y$. Here the local sums for different $k$ may use different
weights. We show next how to attain this upper order using a single
series.

\section{One expansion for all orders}\label{s:pos}
We finish the geometric argument by converting the sampled minimum
into local weights fixed once for each volume. The construction uses
a constant lower bound with slack. It allows the term of order $n$ to
evaluate the full energy.

A bounded local observation of order $q$ is a finite random choice of
a set of at most $q$ sites and a continuous function of the data on
that set. The random choice is made before seeing the variable data.
Expectations are deterministic local sums. The bound on the absolute
value of the observation is uniform over the class, including the volume.

\begin{lem}[Nonnegative corrections]\label{l:conversion}
Suppose $f$ is continuous, $|f|\le1/2$ and, for each $\varepsilon>0$, a bounded local
observation with uniform absolute bias at most $\varepsilon$ exists at
some finite order. Then $f$ admits nonnegative continuous local
corrections to the base $-1$, exact at order $n$, whose truncation
error tends uniformly to zero.
\end{lem}

\begin{proof}
Set $B^{(0)}=-1$, $\delta_0=1/2$, $\delta_j=2^{-j}\delta_0$.
At stage $j$ use the given bounded local estimate of $f$ with
bias at most $\delta_j/8$. By induction $B^{(j-1)}$ is the mean of
a bounded random function of a bounded number of sites, with both bounds
depending only on $j$. Take independent copies of the difference of
these estimators and average enough copies to obtain $Z$ with
\[
 \E|Z-(f-B^{(j-1)})|\le\delta_j/4 .
\]
For example, if the absolute difference of the random variables is bounded
by $H$, take $\lceil(8H/\delta_j)^2\rceil+1$ copies and use the variance
bound. Put
\[
 B^{(j)}=B^{(j-1)}+\E(Z-3\delta_j/2)_+.
\]
Initially $f-B^{(0)}\ge1/2$. If the previous gap is at least
$\delta_{j-1}=2\delta_j$, the positive part at the true gap leaves exactly
$3\delta_j/2$. Its Lipschitz property bounds the new gap between
$5\delta_j/4$ and $7\delta_j/4$. The bounded local representation
continues by taking a sum of independent realizations. Each realized
correction is nonnegative.

Choose strictly increasing deterministic integers $K_j$ bounding the
total number of sites used through each finite stage, including the
copies. Use a stage only if $K_j<n$. Group its expected contributions
by the actual union of sites queried, including repetitions only once.
For instance, if $U_j$ is the union used in the random correction
$C_j=(Z-3\delta_j/2)_+$ at stage $j$, the contribution to $w_S$ is
$\E[\one_{\{U_j=S\}} C_j]$. Its dependence on $X_S$ is continuous
because the random choices have finite support independent of the input.
A later stage may thus contribute even at an earlier cutoff. All such
contributions are nonnegative. At size $n$ add
the nonnegative exact residual from the last stage used. All other
weights can be zero. The resulting sums increase to $f$. Moreover, for $k\ge K_j$
all inputs with $n>k$ have completed at least stage $j$, and their
remaining error is bounded by $7\delta_j/4$. No final
correction is needed to evaluate a cutoff strictly below $n$.

\end{proof}

\step{Order accounting}
Suppose the absolute value of the bounded observation at bias
$\delta_j/8$ is at most $H_j\le C2^{Cj}$ and its order is $q_j$.
The construction can be arranged with
\begin{equation}\label{e:overhead}
 \log K_j\le\max_{1\le i\le j}\log(2+q_i)+O_C(j^2+1).
\end{equation}
Indeed if $T_j$ bounds the absolute value of the random representation
of $B^{(j)}$, take $T_0=1$ and $T_j=2T_{j-1}+H_j$, since the positive
part does not exceed the bound on $Z$ in magnitude. Then
$H_j+T_{j-1}\le 2^{O_C(j+1)}$ and the required copies $N_j$ are
at most $2^{O_C(j+1)}$. With $K_0=1$, one may take
$K_j=1+K_{j-1}+N_j(K_{j-1}+q_j)$. Taking logs and iterating proves
\eqref{e:overhead}.

\begin{proof}[Proof of Theorem~\ref{t:radial}]
Use Proposition~\ref{p:radial}. At stage $j$ choose $b$ of order $2^j$
with a sufficiently large dimension-dependent constant. Take $m$
dyadic of order $2^{2(D+1)j}(1+j)^3$ with a sufficiently large
constant and $d=m^5$. Then the error is at most $\delta_j/8$,
since $R_m=O((1+\log m)^{3/2}/\sqrt m)$. The absolute bound $1+mW$
is $2^{O_D(j+1)}$ and $\log q_j\le 5m\log m
=O_D(2^{2(D+1)j}(1+j)^4)$. Thus \eqref{e:overhead} gives the same
upper order for $\log K_j$. For large $k$ take the largest $j$ with
$C\,2^{2(D+1)j}(1+j)^4\le\log k$ for a sufficiently large $C=C(D)$.
By maximality, $2^{-j}\le C'[(2+j)^4/\log k]^{1/(2(D+1))}$.
The error is $O(2^{-j})=O_D(\rho_D(k))$ since $j=O_D(\log\log k)$.
\end{proof}

\section{Discussion}\label{s:end}
The normalized interaction at the marginal power provides a comparison
between two distinct forms of information. Its decreasing rearrangement
in a row is insufficient for uniform approximation over all placements.
Knowing which sites lie in each distance shell restores convergence.
The box estimate \eqref{e:spatial} also shows why testing spatial averages
alone cannot replace control of the individual interactions. Regularity
of these averages leaves open the possibility of a parity constraint
encoded at sites that are widely separated.

The estimates control a density. They do not imply a volume-independent
absolute error in the total energy or a bound on the distance between
minimizers. The signed-sum model permits cancellations and the positive
series starts from a deliberately lower constant. If a graph with disjoint
components is prescribed in advance, one can apply the construction
separately in each component for which its hypotheses hold, weighting
each density by the fraction of sites in that component. This gives
additivity, but does not impose the ordinary linked-cluster convention
on all induced subgraphs.

Two questions remain. The logarithmic bound for general radial
majorants comes from multiplying branching numbers across sampled
scales. Its optimal dependence on the order is unknown here.
It is also natural to ask for an expansion whose coefficients vanish
on every disconnected induced subsystem of the actual support graph,
with reweighting rules that are stable under changes of that graph.

\appendix
\section{Exact tests for general fixed families}\label{s:duality}
Fix public data $\mathcal D$ including the size, and a compact subset $\cX_{\mathcal D}$
of the finite-dimensional space of clipped inputs. Here $f$ is continuous. Suppose the observation maps $X\mapsto X_S$
are continuous into compact metric spaces. All tests below are within a
single $\mathcal D$ before taking suprema over $\mathcal D$. Use continuous local functions
in this section. Bounds from matching laws also hold for measurable
local sums with integrable terms. Let $\pp,\qq$ range over Borel probability measures on
$\cX_{\mathcal D}$ and $\pp_S,\qq_S$ denote their observed laws.
Use $\TV(\mu,\nu)=\sup_A|\mu(A)-\nu(A)|$. Define
\[
 \Delta_k(\mathcal D,\eta)=\sup\left\{|\E_{\pp}f-\E_{\qq}f|:
     \max_{|S|\le k}\TV(\pp_S,\qq_S)\le\eta\right\}.
\]

\begin{thm}[Two observation tests]\label{t:dual}
For arbitrary signed local sums the infimum uniform error for $\mathcal D$ is
$\Delta_k(\mathcal D,0)/2$. For sums with $\sum_{S\ne\varnothing}\norm{g_S}_\infty\le M$ and a
free constant term, the infimum error equals
\begin{equation}\label{e:rob}
 \max\left\{0,\ \sup_{\pp,\qq}
 \left(\frac12|\E_\pp f-\E_\qq f|-
 M\max_{|S|\le k}\TV(\pp_S,\qq_S)\right)\right\}.
\end{equation}
In particular uniform approximation with some finite budget $M$ and order
$k$ for each desired accuracy is equivalent to
\begin{equation}\label{e:robiff}
 \inf_{k\ge1,\ \eta>0}\sup_{\mathcal D}\Delta_k(\mathcal D,\eta)=0.
\end{equation}
\end{thm}
\begin{proof}
The first assertion is the duality of distance to a linear subspace
in the uniform norm, applied to a version of the approximation problem studied
by Diliberto and Straus \cite{ds}. For completeness, a norm-one annihilating
functional is a signed measure of variation one by the Riesz representation
theorem. Since it kills constants its positive and negative parts have
mass $1/2$. The two normalized laws have identical projections by
annihilation of every local continuous function. The reverse bound
follows by integration, and Hahn--Banach gives equality even if the
subspace needs closure.

For the budgeted convex set use the distance formula
$\sup_{\|\ell\|\le1}[\ell(f)-\sup_g\ell(g)]$, which follows by separating
an open ball about $f$ from the set. Finiteness of this supremum over $g$ requires that
$\ell$ kill constants. A nonzero such functional of norm at most one is
$a(\pp-\qq)/2$ with $0<a\le1$. For this functional the support value is
$aM\max_S\TV(\pp_S,\qq_S)$, by putting the budget into one summand
and using the variation norm of its projected measure. Conversely every
pair of laws gives a feasible functional with $a=1$. This proves
\eqref{e:rob}. For \eqref{e:robiff} choose $\eta,k$ making the modulus
small and $M\ge1/(2\eta)$ to eliminate all other pairs, using
$|f|\le1/2$. Necessity follows by bounding the difference of expectations
by twice the approximation error plus $2M\eta$.
\end{proof}

If $m_0=\sum_{S\ne\varnothing}\norm{g_S}_\infty$ is nonzero, choose
$S$ with probability $p_S=\norm{g_S}_\infty/m_0$ and return
$g_\varnothing+g_S/p_S$. Its expectation is the desired sum.
At $m_0=0$ use the constant alone. The free constant is bounded by $M+2$
for errors at most one. Conversely a bounded random observation with
input-independent support selection gives such a sum by averaging.
We use finite randomization and continuous functions in this equivalence.

\begin{cor}\label{c:box}
For induced data on product boxes of field and pair intervals
with the entrywise absolute majorant of row sums at most one, a
uniformly convergent series of nonnegative corrections to the base
$-1$ exists if and only if \eqref{e:robiff} holds.
\end{cor}
\begin{proof}
Sufficiency follows from Theorem~\ref{t:dual} and Lemma~\ref{l:conversion}.
Let $b_{ij}$ denote the majorant. Fields are clipped as in Section~\ref{s:results}.
For the converse choose a cutoff $k$ with small uniform error.
Discretize each field interval and bond interval into a fixed finite
grid of at most $q$ points per coordinate, with mesh at most $2/(q-1)$
for fields and $2b_{ij}/(q-1)$ for bonds, including endpoints.
Constant coordinates need only one point. Independent linear interpolation
on this product grid preserves nonnegativity and locality. The error
it adds is at most $3/(q-1)$ by the Lipschitz estimate for $f$ in
\eqref{e:cost} (the shifted site cost is 1-Lipschitz). Under the
independent uniform grid law, the sum of expectations of the weights
is at most $3/2$. Each grid maximum is at most
$q^{k(k+1)/2}$ times its own expectation, since at most $k(k+1)/2$
coordinates are seen. The interpolated sum therefore has a uniform
finite budget for each fixed accuracy. Apply Theorem~\ref{t:dual}.
\end{proof}

\section{Two finite examples}\label{s:exact}
The code construction gives more than a lower bound. We record what can
be computed exactly for its finite instances, then give a related test
when the input consists of arbitrary bond signs.

\subsection{Two cosets, with all public parameters fixed}
Use the constructions of Section~\ref{s:code} for any such matrix $M$.
Take $\lambda>0$, $C=\operatorname{im}M$, $\omega\notin C$, and put
\[
 r_*=\min\{|\operatorname{supp}a|:\ a\in C^\perp,\
                    a\cdot\omega=1\text{ over }\mathbb F_2\}.
\]
Consider the restricted family with $\beta\in C\cup(\omega+C)$.
On this family $f$ has exactly two values, separated by
\[
 g=\frac{2\lambda t}{64n}\operatorname{dist}(\omega,C).
\]
Indeed, after doubling the variable penalty in construction (F) becomes
$\eqbit{z_e}{\beta_e}+\eqbit{1-z'_e}{\beta_e}$, so its constant is one
and its two linear coefficients cancel in their sum. At that stage
the fields are centered at $-24$ with deviations at most one, since
the square part is invariant under complementation. All fields remain
negative after the subsequent operations and their sum is fixed. Thus
neither the omitted constant nor the singleton subtraction depends on
the chosen word. In (B) this is immediate from symmetry.

\step{Exact threshold}
In (F) the infimum worst absolute error equals $g/2$ when
$k<r_*$, and zero for $k\ge r_*$. The same statement holds for construction (B)
with whole incident rows. For construction (B) with just induced data the
threshold is $2r_*$.
To see this, a coordinate projection onto $I$ of the two uniform
cosets differs if and only if some $a$ as above is supported on $I$.
This is the finite-dimensional separation of a vector from a binary
subspace. In (F) a single designated site field reads one $\beta_e$.
In (B) a single incident row reads one, while for induced data the only varying
edges are within disjoint private sets for the individual equations.
Reading a coordinate then requires at least two sites, and two suffice
by checking the designated $z_e,u_e$ bond. Twins and the constant
background preserve these properties. Below the indicated threshold
matching laws give the lower bound, and the midpoint attains it.
At the threshold a single local term can read the parity $a\cdot\beta$
and return the corresponding constant value. This last step uses the
two-coset promise and does not give recovery on all inputs.

\step{An eight-coordinate example}
Take $v=2$ and all eight triples selecting one column from each
of three groups of two. The image consists of the $16$ affine binary
functions on $\F_2^3$, indexed by the triple of column choices.
Let $\omega$ flip two fixed coordinates. All nonzero words have
weight four or eight, so the translated code has distance two.
All triples of distinct positions are affinely independent, while
an affine plane through exactly one of the two flipped positions
gives a separating parity. Hence $r_*=4$.

Use the doubled core without padding, $t=\lambda=1$, the factor $1/64$
and the same complete background. Table~\ref{tab:example} follows
from the two-coset calculation. The error below the threshold is attained
by the midpoint of the two densities. Once the required number of sites
is reached the error is zero.

\begin{table}[!htb]
\centering
\caption{Exact local approximation on the two promised cosets.
The threshold counts sites with induced observations}
\label{tab:example}
\begin{tabular}{@{}lcccc@{}}\toprule
Variable data & Sites & Separation & Error below threshold & Threshold\\
\midrule
Fields (F)&44&$1/704$&$1/1408$&4\\
Bonds (B)&92&$1/1472$&$1/2944$&8\\
\bottomrule
\end{tabular}
\end{table}

\subsection{A weighted graph with arbitrary bond signs}
On a fixed labelled graph $G=(V,\mathcal E)$, let $w_e\ge0$ be public.
Here the local data are the signs (bits $\beta_e$) on internal edges.
Define
\[
 h(\beta)=\frac1n\min_{x\in\mathbb F_2^V}
        \sum_{e=uv}w_e\one_{\{x_u+x_v\ne\beta_e\}},
\]
with addition over the binary field. This is a signed disagreement
energy, also described by switching of signed graphs \cite{signed}.
The observation convention in this example is on the original pair
tables. Expanding them into fields and then revealing the resulting
exterior-dependent fields could give additional information.

Write $\mathcal Z_k$ for the edge subsets $F$ with even degree at every
vertex and at most $k$ incident vertices, including the empty set. Then
the exact minimax local-sum error over all signs is the finite linear
program
\begin{equation}\label{e:cycle}
 \min_{a_F\in\R}\max_{\beta\in\mathbb F_2^{\mathcal E}}
 \left|h(\beta)-\sum_{F\in\mathcal Z_k}
            a_F(-1)^{\sum_{e\in F}\beta_e}\right|.
\end{equation}
Each summand is admissible. Conversely any function of internal signs
is a linear combination of binary characters supported on those edges,
by orthogonality on the finite cube. Average an approximant over changes
$\beta_{uv}\mapsto\beta_{uv}+t_u+t_v$ for uniform vertex bits $t$.
This preserves $h$ by changing variables, never increases the worst
error and kills precisely the characters with an odd-degree vertex.
This proves \eqref{e:cycle}. If the girth exceeds $k$, only constants
remain, so the error is exactly $\max_\beta h(\beta)/2$ as $\min h=0$.
The reduction is a finite characterization for any placement and
weights. Its size can be exponential.

\section*{Supplementary information}
\noindent The scripts in \texttt{anc/} reproduce Fig.~\ref{f:ring}, check the finite examples in Table~\ref{tab:example} and \eqref{e:pin}, and compare \eqref{e:leaf} with recursive resampling. The proofs are independent of these checks.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} No funding was specifically awarded for this study.

\smallskip\noindent\textbf{Competing interests.} The author has no relevant
financial or non-financial interests to disclose.

\smallskip\noindent\textbf{Author contributions.} Gaozhe Jiang formulated the research question and contributed to the mathematical derivations.

\smallskip\noindent\textbf{Data availability.} The files \texttt{anc/figure.csv} and \texttt{anc/table1.csv} contain the data for Fig.~\ref{f:ring} and Table~\ref{tab:example}, respectively.

\smallskip\noindent\textbf{Code availability.} Run \texttt{finite\_checks.py},
\texttt{independent\_checks.py} and \texttt{figure.py} with Python 3.12 in \texttt{anc/}.

\smallskip\noindent\textbf{AI use declaration.} The author used ChatGPT (OpenAI) to assist in developing mathematical arguments, writing verification code, and drafting and revising the manuscript, and takes full responsibility for its content.


\end{document}